\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\jumpProof}[1]{\hyperref[#1]{\textup{Proof}}}
\allowdisplaybreaks[1]
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\title[Normalized dilations for two binomial sums]{Normalized dilations and Bernoulli corrections for two binomial sums of Sun}
\hypersetup{pdftitle={Normalized dilations and Bernoulli corrections for two binomial sums of Sun},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We prove the two normalized dilation laws in Conjecture 31 of Z.-W. Sun for every prime greater than three and every positive multiplier. Commuting differences in a terminating sum give the full fifth-power denominator at base $-256$. A second direction of summation transfers the calculation to base $4096$ and identifies the first Bernoulli correction to the normalized quotient. We also prove the full-length and half-length congruences at both bases. At the positive base an inverse binomial shift and a harmonic shuffle determine the half-length sum modulo $p^7$.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}
Conjecture~31 of Z.-W. Sun \cite{sun} asks how the same two weighted binomial sums behave under two operations. One increases the length by a prime factor. The other shortens a sum of prime length to its first half, including the middle term. In the first question an endpoint binomial coefficient can contribute arbitrarily many additional powers of the prime. In the second, the two truncations already differ at the first Bernoulli correction.

For an odd prime $p$, normalize $v_p(p)=1$ and write
\[
 B_k=\binom{2k}k,\qquad C_k=\binom{3k}k,\qquad
 W(n)=v_p(n B_n),\qquad S_N=\sum_{k=0}^{N-1}\frac{P(k)A_k}{M^k}.
\]
We use the following two rows throughout. A superscript $a$ or $b$ on $S_N$ specifies the row when both occur together. We denote the Bernoulli numbers by $\mathcal B_j$, with $\mathcal B_1=-1/2$.
\begin{center}
\begin{tabular}{ccll}\hline
Row&$M$&$A_k$&$P(k)$\\ \hline
31a&$-256$&$B_k^5$&$10k^2+6k+1$\\
31b&$4096$&$B_k^4C_k$&$74k^2+27k+3$\\
\hline
\end{tabular}
\end{center}
\begin{thm}\label{tb}
For row 31a, every $p>3$ and every $n\ge1$, put $h=(p-1)/2$ and let $\beta=\mathcal B_{p-3}$ be a Bernoulli number. Then
\begin{align*}
 v_p(S_{pn}-p^2S_n)&\ge5+5W(n),\\
 S_p&\equiv p^2-\tfrac76p^5\beta\pmod{p^6},\\
 S_{h+1}&\equiv p^2+\tfrac73p^5\beta\pmod{p^6}.
\end{align*}
\hfill\jumpProof{pb}
\end{thm}
The last two formulas give both statements of \cite[Conjecture 31(ii)]{sun}. The valuation bound proves the first assertion in 31(i) with the complete denominator $(pn)^5 B_n^5$, including arbitrarily many carries in $n+n$. The second assertion of 31(i) involves the distinct row 31b.
Guillera and Zudilin \cite[pp.~8--9]{gz} proved the half truncation at precision $p^5$. We use the Wilf--Zeilberger pair as given in \cite[(2.1)]{mao}, a congruence of Mao \cite{maotail} for a different series and a congruence of Tauraso \cite{taur}.

\begin{thm}\label{tbpos}
For row 31b, $p>3$ and $n\ge1$, define
\[
 D_n^{\,b}=(pn)^5 B_n^4 C_n .
\]
Then, with $\beta$ as in Theorem~\ref{tb},
\[
 \frac{S_{pn}-p^2 S_n}{D_n^{\,b}}\in\Zp,\qquad
 \frac{S_{pn}-p^2 S_n}{D_n^{\,b}}\equiv\frac{1792\beta}{3\cdot4096^n}\pmod p.
\]
In particular $S_p\equiv3p^2+7p^5\beta\pmod{p^6}$.
\hfill\jumpProof{pbpos}
\end{thm}
This proves the second normalization of \cite[Conjecture 31(i)]{sun} for every $p>3$ and the full-length formula of \cite[Conjecture 31(iii)]{sun} in that range. For the full-length formula at $p=3$ see the end of the proof of Corollary~\ref{halfpositive}. The common quotient in \eqref{shared} explains why the two full-length Bernoulli terms have a fixed ratio.
\begin{cor}\label{halfpositive}
For row 31b and every odd prime $p\ne5$ one has
\[
 S_{(p+1)/2}\equiv3p^2-\frac94p^3\sum_{i=1}^{p-1}\frac1i\pmod{p^7}.
\]
\hfill\jumpProof{finish31}
\end{cor}
This proves the half-length formula in \cite[Conjecture 31(iii)]{sun}.
The proof reduces the last digit to an inverse central binomial sum and
an interior product. A shift through half-integer parameters evaluates
the former. In the latter, a shuffle of two multiple polylogarithms
cancels the mixed harmonic moment. Together with
Theorems~\ref{tb} and~\ref{tbpos}, this treats all three parts of
\cite[Conjecture 31]{sun}.

\section{Proof strategy and dependencies}
The negative-base calculation compares two ways of applying a parameter shift and a dilation. A determinant controls four Taylor coefficients. At five it is necessary to keep a separate basis for the polynomial functional. The positive-base calculation starts with a shift suggested by Guillera \cite[Example~53]{guillera}. Its diagonal and vertical paths meet in a common quotient. The final half-length calculation separates the endpoint of the shift from the interior, so the last two harmonic evaluations can be proved independently.

\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,box/.style={align=center,draw=black!58,
  rounded corners=1.25pt,text width=58mm,inner sep=4pt,minimum height=10mm},
  input/.style={box,dashed,draw=citeblue},result/.style={box,draw=black!62,fill=black!6}]
\node[input] (n00) at (-3.48,-0.0){Wilf--Zeilberger pair \cite{mao}\\Harmonic inputs \cite{maotail,taur}};
\node[input] (n01) at (3.48,-0.0){Guillera shift \cite{guillera}\\Positive-base deformation};
\node[box] (n10) at (-3.48,-1.56){Four coefficients and the prime five\\Lemmas \ref{fourjets} and \ref{five}};
\draw[->] (n00) -- (n10);
\node[box] (n11) at (3.48,-1.56){Two paths to the diagonal\\Section \ref{pos31}};
\draw[->] (n01) -- (n11);
\node[result] (n20) at (-3.48,-3.12){Base $-256$\\Theorem \ref{tb}};
\draw[->] (n10) -- (n20);
\node[result] (n21) at (3.48,-3.12){Base $4096$\\Theorem \ref{tbpos}};
\draw[->] (n11) -- (n21);
\draw[->] (n20.east) -- (n21.west);
\node[box] (w) at (-3.48,-4.68) {Endpoint and interior sums\\Lemmas \ref{W31} and \ref{I31}};
\node[result] (c) at (3.48,-4.68) {Half length modulo $p^7$\\Corollary \ref{halfpositive}};
\draw[->] (w) -- (c);
\draw[->] (n21) -- (c);
\end{tikzpicture}
\end{center}
\section{The fifth power at negative base}
\subsection{A polynomial shift}
For $N\ge1$ set
\begin{align*}
 \mathcal A_N(z)&=\sum_{m=0}^{N-1}(10m^2+12mz+4z^2)(-1)^m B_m
       \left(\frac{(z)_m}{m!}\right)^4,\\
 E_N(z)&=\prod_{j=1}^{N-1}(1+z/j),\qquad
 D_N(z)=2N(N+2z)(-1)^N B_NE_N(z)^4 .
\end{align*}
Here $(z)_m$ is the rising factorial. We have $\mathcal A_N(1/2)=S_N$ and $\mathcal A_N(0)=0$. The pair in \cite[(2.1)]{mao} gives
\begin{equation}\label{shift}
 \mathcal A_N(z)-\mathcal A_N(z+1)=D_N(z).
\end{equation}
Indeed, writing $f_m$ for the summand, $f_m(z)-f_m(z+1)=D_{m+1}(z)-D_m(z)$ with $D_0=0$. This follows by using $(z+1)_m/(z)_m=(z+m)/z$ and $(m+1)B_{m+1}=2(2m+1)B_m$, then extending polynomially. Since $E_N(-N-z)=(-1)^{N-1}E_N(z)$, the two polynomials $\mathcal A_N(1-N-z)$ and $\mathcal A_N(z)$ have the same first difference. They agree at the fixed point, giving
\begin{equation}\label{reflect}
 \mathcal A_N(1-N-z)=\mathcal A_N(z).
\end{equation}

\begin{lemma}\label{norm}
For $p>3$, $a\ge1$ and $c\in\Zp$ one has
\[
 R(a,c)-1\in p^3 a c(a+c)\Zp,\qquad
 R(a,c)=\prod_{\substack{1\le j<pa\\p\nmid j}}(1+pc/j).
\]
\end{lemma}
\begin{proof}
For $c\in\Zp$ the product
$\prod_{1\le j<pa,\ p\nmid j}(1+pc/j)$ is one modulo $p^3$.
In each complete residue block the inverse square sum vanishes modulo $p$ by the finite field power sum, and the inverse sum vanishes modulo $p^2$ by pairing complementary residues and using that same inverse square sum. Expanding through degree two proves the product formula.
For $c$ an auxiliary variable write
\[
 R(a,c)=\prod_{\substack{1\le j<pa\\p\nmid j}}(1+pc/j)
       =\prod_{i=0}^{a-1}\frac{G(i+c)}{G(i)},\qquad
 G(x)=\prod_{j=1}^{p-1}(px+j).
\]
We show $(R-1)/p^3$ is a uniform limit of integral polynomials in $a,c$ for $a\ge0$ and $c\in\Zp$.

For $k\ge1$ the coefficient of $x^k$ in $G$ is divisible by $p^{\max(3,k)}$. The only cases needing explanation are $k=1,2$, which follow from the inverse sums above. In $G(i+c)-G(i)$ the contribution of $x^k$ has degree at most $k-1$ in $i$. Expanding $1/G(i)$ as a power series in $pi$ therefore gives
\[
 G(i+c)/G(i)=1+\sum_{r\ge3}p^r V_r(i,c),
 \qquad V_r\in\Zp[i,c],\quad \deg_i V_r\le r-1 .
\]
In $R(a,c)=\sum_{r\ge0}p^r H_r(a,c)$ take $H_0=1$, $H_r(0,c)=0$ for $r>0$ and
\[
 H_r(a+1,c)-H_r(a,c)=\sum_{j=3}^r V_j(a,c)H_{r-j}(a,c).
\]
Inductively $H_r$ has degree at most $r$ in $a$ and belongs to $\Zp[c]$ at every nonnegative integer $a$. Its coefficients in the basis $\binom{a}{k}$ thus belong to $\Zp[c]$ by finite differences.
For $r\ge3$, $r-v_p(r!)\ge3$ and tends to infinity, by inspection at $r=3$ and the bound $v_p(r!)\le r/4$ thereafter.
Since $H_1=H_2=0$, this proves the asserted uniform approximation.

In fact the coefficients of each $p^{r-3} H_r$ for $r\ge3$ belong to $\Zp$ and tend uniformly to zero as $r$ grows. Each $H_r$ for $r>0$ vanishes at $a=0$ and at $c=0$ (every $V_j$ vanishes there in $c$). At fixed $a\ge1$ it follows that $(R-1)/(p^3 ac)$ is a convergent series in $c$ with integral coefficients tending to zero. It vanishes at $c=-a$ because $R(a,-a)=1$ by $j\mapsto pa-j$ and the even number of factors. Subtracting this value term by term supplies $c+a$, proving the lemma.
\end{proof}

\subsection{Two compatible shifts}
We now prove the first assertion of Theorem~\ref{tb}. The shift in the parameter will supply a division whose leading coefficient remains a unit at five. We then use the first four Taylor coefficients at terminating parameters to determine the remainder. The use of restricted series and separation by base-$p$ digits is related to the companion argument for Sun's Conjecture~17 \cite{fortyeight}. We include the details here.

Write $\mathcal R=\Zp\langle x,z\rangle$ for the restricted series with integral coefficients tending to zero as total degree grows. We use $\mathcal R_{\mathbb Q}=\mathcal R[1/p]$ for the version over $\mathbb Q_p$. Congruences of series are coefficientwise. Evaluation at nonnegative integers in either variable determines a restricted series uniquely. Indeed, a nonzero univariate series cannot vanish at all sufficiently small nonzero powers of $p$, by dominance of its first nonzero term. The claim follows one variable at a time.

For this proof only, use the notation
\[
 t_n(z)=(-1)^n B_n\left(\frac{(z)_n}{n!}\right)^4,\qquad
 f_n(z)=(10n^2+12nz+4z^2)t_n(z),
\]
\[
 \mathcal D_n(z)=\frac{\mathcal A_{pn}(pz)-p^2\mathcal A_n(z)}{p^5}
\]
with $\mathcal A_0=\mathcal D_0=0$. Define two operators, writing $L$ for a series in $x,z$,
\begin{align*}
 \mathcal J L&=(x+z)^4 L(x,z+1)-z^4 L(x,z),\\
 \mathcal K L&=x^5 L(x,z)+2(2x+1)(x+z)^4 L(x+1,z).
\end{align*}

\begin{lemma}\label{compat}
There are $Q,R_0\in\mathcal R$ and $C\in\mathcal R_{\mathbb Q}$ with $\deg_x R_0\le3$, $\deg_x C\le4$ such that
\begin{align}
 \mathcal F_n(z)&:=\mathcal D_n(z)+n^5 t_n(z)Q(n,z),\nonumber\\
 \mathcal F_{n+1}(z)-\mathcal F_n(z)&=t_n(z)C(n,z),\label{horiz}\\
 \mathcal F_n(z)-\mathcal F_n(z+1)&=n(-1)^n B_n E_n(z)^4R_0(n,z)\qquad(n\ge1),\label{vert}\\
 \mathcal J C&=\mathcal K R_0.\label{compatid}
\end{align}
\end{lemma}
\begin{proof}
Use $R(x,z)$ from Lemma~\ref{norm}. Its proof shows coefficientwise that $R\in1+p^3\mathcal R$, also upon substituting $z=x$. Put $U(x,z)=R(x,x)R(x,z)^4$. From \eqref{shift}, summing $p$ successive differences beginning at $pz$ gives
\[
 \mathcal D_n(z)-\mathcal D_n(z+1)=n(-1)^nB_n E_n(z)^4\,H(n,z)
\]
where $H\in\mathcal R$ is
\begin{align*}
 H(x,z)={}&2(x+2z)\frac{U(x,z)-1}{p^3}\\
 &+2U(x,z)\sum_{i=1}^{p-1}(p(x+2z)+2i)
 \left(\frac{(x+z)(p(x+z)+1)_{i-1}}{(1+pz)_i}\right)^4 .
\end{align*}
Indeed $B_{pn}=B_n R(n,n)$, $E_{pn}(pz)=E_n(z)R(n,z)$ and the ratio $E_{pn}(pz+i)/E_{pn}(pz)$ is $(p(n+z))_i/(1+pz)_i$. These identities of rational functions suffice even at roots of the factors. Every denominator in the finite sum is a unit.

Divide $H=\mathcal J Q+R_0$ with $\deg_x R_0\le3$. To do this modulo each $p^a$, work with polynomials and remove a leading term $x^j b(z)$, $j\ge4$, by subtracting $\mathcal J(x^{j-4}b(z-1))$. Translation in $z$ is invertible, so the quotient and remainder are unique and compatible as $a$ increases. They therefore give integral restricted series. Since $n^5 t_n(z)=n(-1)^nB_n z^4 E_n(z)^4$, this gives \eqref{vert}.

For the horizontal difference, the quotient
\[
 \frac{\sum_{i=0}^{p-1} f_{pn+i}(pz)-p^2 f_n(z)}
 {p^5 t_n(z)}
\]
extends to a restricted series over $\mathbb Q_p$ in $n,z$. In fact $t_{pn}(pz)/t_n(z)=U(n,z)$ by removing multiples of $p$. The further ratio for $i$ steps is
\[
 \frac{t_{pn+i}(pz)}{t_{pn}(pz)}
 =(-1)^i\prod_{j=1}^{i}\frac{2(2pn+2j-1)}{pn+j}
 \left(\frac{(p(n+z))_i}{(pn+1)_i}\right)^4
\]
with all denominator factors units. Subtracting $\mathcal K Q$ from the extended quotient gives $C$ in \eqref{horiz} by the adjacent factorial ratio. Taking the two differences in either order and using $t_n(z+1)/t_n(z)=(n+z)^4/z^4$ yields \eqref{compatid} for positive integral $x=n$, hence identically. Its right side has $x$-degree at most eight. After clearing any fixed power of $p$ in the denominators, the same leading-term division modulo every $p^a$ gives $\deg_x C\le4$.
\end{proof}

\subsection{Four Taylor coefficients at terminating parameters}
\begin{lemma}\label{fourjets}
Write $C(x,z)=\sum_{j=0}^4 c_j(z)x^j$ as in Lemma~\ref{compat}. If $C\ne0$, then $p=5$ and
\[
 m:=\min_j\bigl(j+\operatorname{ord}_{z=0}c_j\bigr)\ge4,\qquad
 \operatorname{ord}_{z=0}c_4=m-4.
\]
\end{lemma}
\begin{proof}
For $0\le l<n$ the expansion
\[
 \mathcal A_n(z)=4(z+l)^2+O((z+l)^4)
\]
holds at $z=-l$. Indeed translate $z$ to $z+l$ by \eqref{shift}. All intervening $E_n$ have a zero there, and at zero only $f_0$ contributes below degree four. The same assertion at the upper scale shows that $\mathcal D_n$ vanishes to order at least four at $-l$. So does $t_n$, whence by \eqref{horiz}
\begin{equation}\label{termination}
 \sum_{k=0}^l t_k(z) C(k,z)\equiv0\pmod{(z+l)^4}.
\end{equation}
Here the congruence means Taylor coefficients at $-l$ over $\mathbb Q_p$.

Let $l=a p^N$, $a=1,2$, with $N$ positive and even. Set $y=1-u$, $z=-ly$, and work modulo $u^4$. The five sums
\[
 M_j(a,N,y)=\sum_{k=0}^l(-1)^kB_k\binom{ly}{k}^{\!4}
                  (k/l)^j,\qquad 0\le j\le4,
\]
are integral, with $0^0=1$. For $k>0$ this follows from
\[
 \binom{ly}k=(-1)^{k-1}\frac{ly}{k}\prod_{i=1}^{k-1}(1-ly/i)
\]
and $v_p(k)\le N$. Put $e=0$ if $p>5$, and $e=-1$ if $p=5$. We claim that modulo $p$,
\begin{align}
 M_j(a,N,y)&\equiv
 \sum_{b=0}^{a}(-1)^b B_b\binom{ay}{b}^{\!4}(b/a)^j \nonumber\\
 &\quad+\boldsymbol{1}_{j=4}\,e\,y^4
 \sum_{b=0}^{a-1}(-1)^b B_b\binom{ay-1}{b}^{\!4}.\label{jets}
\end{align}
For $k=bp^N$ the product retains just the factors $i$ divisible by $p^N$, giving the first sum. For $k=bp^N+s$ with $0<s<p^N$, the contribution vanishes unless $j=4$. For that column the factor after removing $(-1)^kB_k$ reduces to $y^4\binom{ay-1}{b}^4$. The central coefficient $B_k$ modulo $p$ is the product of the central coefficients of the individual digits, by Lucas' theorem, with both sides zero if any doubling carry occurs. The sign separates since $p$ is odd. The remaining sum over $s$ is therefore
\[
 \left(\sum_{i=0}^{h}(-1)^i B_i\right)^N-1
 \equiv (5^h)^N-1\equiv e\pmod p
\]
because $(-1)^iB_i\equiv4^i\binom hi$. This proves \eqref{jets}.

Assume $C\ne0$ and let $m$ be as in the statement, with the order of zero taken as infinity. Put
$\alpha_j=(-1)^{m-j}[z^{m-j}]c_j(z)$, reading negative coefficient indices as zero. Multiply $C$ by a common scalar for this argument so that the $\alpha_j$ are integral and at least one is a unit. Substitute $z=-ly$ into \eqref{termination} and divide by $l^m y^m$. Every term of larger weighted degree has a positive power of $l$, with coefficient valuations bounded below by restrictedness. Hence for all sufficiently large even $N$,
\[
 \sum_{j=0}^4 \alpha_j y^{-j}M_j(a,N,y)=0
 \quad\text{in }\mathbb F_p[u]/(u^4).
\]
For $a=1$ the five columns are
\[
 1-2y^4,\quad -2y^3,\quad -2y^2,\quad -2y,\quad -2+e.
\]
The first four are independent. Indeed $y^4\equiv 4y^3-6y^2+4y-1$ modulo $(1-y)^4$, so the first column has constant coefficient three in the basis $1,y,y^2,y^3$, while the next three span $y,y^2,y^3$. Thus $\alpha_4\ne0$ modulo $p$. If $p>5$, adjoining the constant coefficient from $a=2$ gives the matrix
\[
 \begin{pmatrix}
 -1&-2&-2&-2&-2\\
 8&6&4&2&0\\
 -12&-6&-2&0&0\\
 8&2&0&0&0\\
 -25&-10&-2&2&4
 \end{pmatrix}
\]
of determinant $16$, a contradiction. The remaining case has $p=5$ and $\alpha_4\ne0$, giving both assertions about orders.
\end{proof}

\subsection{The exceptional prime five}
\begin{lemma}\label{five}
For $p=5$ the polynomial $C$ in Lemma~\ref{compat} is zero.
\end{lemma}
\begin{proof}
Suppose $C\ne0$. First we show $c_4(0)=0$. Use the linear functional $\mathfrak L$ on $\mathbb Q_5[x]$ given on the monic basis $\rho_j(x)=(x+1/2)_j$ by
\[
 \mathfrak L(\rho_j)=\frac{(1/2)_j}{5^j}.
\]
It annihilates $\mathfrak K q=xq(x)+2(2x+1)q(x+1)$ because
$\mathfrak K\rho_j=5\rho_{j+1}-(j+1/2)\rho_j$.
For integers $b\ge1$ put $P_b(x)=\prod_{i=1}^{b-1}(x+i)^4$. We have
\begin{equation}\label{functional}
 \mathfrak L\big(P_b(x) C(x,b)\big)=0 .
\end{equation}
In fact \eqref{compatid} at $z=0$, after cancelling $x^4$, gives $C(x,1)=\mathfrak K(R_0(x,0))$. At $z=b$ multiply \eqref{compatid} by $P_b$ to obtain
\[
 P_{b+1} C(x,b+1)-b^4 P_b C(x,b)=\mathfrak K(x^4 P_b R_0(x,b)).
\]
This proves \eqref{functional} by induction.

Take $b=5^N$ and expand
\[
 P_b(x) C(x,b)=\sum_{d=0}^{4b} a_d(b)\rho_{4b-d}(x),\qquad a_0(b)=c_4(b).
\]
All coefficients $a_d(b)$ have valuations bounded below uniformly in $b,d$, by restrictedness of $C$ and monic integral basis conversion. For each fixed $d>0$ we claim $a_d(b)\to0$ in $\mathbb Q_5$. The coefficient $d$ places below the leading degree of $x^4P_b=\prod_{i=0}^{b-1}(x+i)^4$ tends to zero. Indeed it is an elementary symmetric polynomial of fixed order in four copies of the list $0,\ldots,b-1$. By Newton's identities it is a rational polynomial in $b$ vanishing at zero, as every positive power sum of this list has that property. The same reasoning applies to $\rho_{4b}$ with the list $1/2,3/2,\ldots,4b-1/2$. As $c_j(b)\to0$ for $j<4$ by Lemma~\ref{fourjets}, descending comparison of the coefficients proves the claim by induction on $d$. The coefficients of the already subtracted basis polynomials are integral.

Divide \eqref{functional} by $\mathfrak L(\rho_{4b})$. The factor at $a_d(b)$ is
\[
 \frac{\mathfrak L(\rho_{4b-d})}{\mathfrak L(\rho_{4b})}
 =\frac{10^d}{\prod_{s=1}^d(8b-2s+1)}.
\]
For $1\le d\le4b$ its valuation is at least $3d/4-\lfloor\log_5(16d)\rfloor$. Indeed, at most $d/5^j+1$ factors are divisible by $5^j$. If $2d-1<b$, their valuations are those of $2s-1$, since $b=5^N$. Otherwise all the positive factors are at most $8b\le16d$. In either case only $j\le\lfloor\log_5(16d)\rfloor$ contribute. The bound tends to infinity uniformly in $b$. Consequently every fixed positive $d$ contributes a term tending to zero and the tails are uniformly small. The term $a_0(b)$ must also tend to zero, giving $c_4(0)=0$.

Lemma~\ref{fourjets} now forces $m\ge5$. To finish, insert $x=zX$ in \eqref{compatid} and reduce modulo $(X+1)^4$:
\[
 C(zX,z)\equiv-z X^5 R_0(zX,z)\pmod{(X+1)^4}.
\]
The left side is divisible by $z^5$ and $X$ is invertible modulo $(X+1)^4$. Thus $R_0(zX,z)$ is divisible by $z^4$ even before reduction, since its degree in $X$ is at most three. Each coefficient of $R_0(x,z)$ therefore vanishes at $z=0$. We get $C(x,1)=0$ by the base step of \eqref{functional}. If $C(x,b)=0$ for any positive integer $b$, reduction of \eqref{compatid} modulo $(x+b)^4$ gives $x^5R_0(x,b)\equiv0$. Since $b\ne0$ in $\mathbb Q_5$, this implies $R_0(x,b)=0$ by the degree bound and then $C(x,b+1)=0$. The positive integers determine the restricted coefficients, contradicting $C\ne0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tb}, first assertion]\phantomsection\label{pb}
Lemmas~\ref{fourjets} and~\ref{five} give $C=0$ for every $p>3$. Since $\mathcal F_0=0$, \eqref{horiz} proves the exact identity
\[
 \mathcal A_{pn}(pz)-p^2\mathcal A_n(z)=-p^5 n^5 t_n(z)Q(n,z).
\]
At $z=1/2$ the right side has valuation at least $5+5W(n)$. To return from $\mathcal A_{pn}(p/2)$ to $S_{pn}$, the remaining steps in \eqref{shift} have $z=k-1/2$, $1\le k\le h$. At these points
\[
 E_{pn}(z)=\frac{pn B_{pn}}{4^{pn}}\frac{(pn+1/2)_{k-1}}{(1/2)_k}.
\]
The denominator is a unit and $v_p(B_{pn})=v_p(B_n)$, so each $D_{pn}(z)$ has valuation at least $5+5W(n)$. This proves the desired normalization at every multiplier.
\end{proof}

\subsection{The two Bernoulli terms}
\begin{proof}[Proof of Theorem~\ref{tb}, last two assertions]
At $p=5$ direct summation gives $S_5\equiv9400$ and $S_3\equiv12525$ modulo $15625$, as required by $\beta=1/6$. Suppose $p>5$. Write $L_s=\sum_{i=1}^{p-1}i^{-s}$, $K_s=\sum_{i=1}^h i^{-s}$, $H=L_1$. We record
\[
 K_3\equiv-2\beta\pmod p,\qquad
 L_2\equiv\tfrac23p\beta\pmod{p^2},\qquad H\equiv-\tfrac13p^2\beta\pmod{p^3}.
\]
Indeed $K_3\equiv\sum_{i=1}^h i^{p-4}$, which by the Bernoulli polynomial difference formula equals modulo $p$ the quotient $(\mathcal B_{p-3}(1/2)-\beta)/(p-3)$. Use $\mathcal B_j(1/2)=(2^{1-j}-1)\mathcal B_j$. The Bernoulli coefficients here are integral at $p$ by the defining recurrence. Pairing $i,p-i$ and then $2i,p-2i$ for $1\le i\le h$ gives
\[
 L_2\equiv2K_2+2pK_3\equiv K_2/2+pK_3/4\pmod{p^2}.
\]
This yields $3L_2\equiv-pK_3\pmod{p^2}$. Reversing the full harmonic sum and using $L_3\equiv0\pmod p$ gives $2H\equiv-pL_2\pmod{p^3}$.

Expansion of the product now gives
\[
 E_p(pt)\equiv1-\tfrac13p^3\beta t(t+1)\pmod{p^4},
 \qquad B_p=2E_p(p).
\]
The linear and quadratic coefficients use $H$ and $(H^2-L_2)/2$, and the cubic elementary symmetric sum vanishes modulo $p$ by $L_3\equiv0$. For $1\le i<p$, removing the factor at $j=p-i$ gives
$E_p(pt+i)\equiv p(t+1)/i\pmod{p^2}$, since the remaining numerator residues omit $i$ from the nonzero residues. Thus the sum of $D_p(pt+i)$ over these $i$ vanishes modulo $p^6$, being congruent to $-8p^5(t+1)^4L_3$. The term $i=0$ gives
\[
 \mathcal A_p(pt)-\mathcal A_p(p(t+1))
 \equiv-4p^2(1+2t)\{1-p^3\beta(2+4t(t+1))/3\}\pmod{p^6}.
\]
Since $(1+2t)(2+4t(t+1))=2((t+1)^4-t^4)$, summation and continuity give
\[
 \mathcal A_p(pu)\equiv4p^2u^2-\tfrac83p^5\beta u^4\pmod{p^6}
 \qquad (u\in\Zp).
\]
In particular $\mathcal A_p(p/2)\equiv p^2-p^5\beta/6$. For $z=k-1/2$, $1\le k\le h$, the omitted numerator at $j=p/2-z$ gives $E_p(z)\equiv p/(2z)\pmod{p^2}$. Thus $D_p(z)\equiv-4p^5/(2k-1)^3\pmod{p^6}$. The sum of the odd inverse cubes is $L_3-K_3/8\equiv\beta/4\pmod p$. This proves the full formula.

For the half formula put
\[
 U=\sum_{j=1}^{h}\frac{(-1)^j B_j}{j^2},
 \qquad V=\sum_{j=1}^{h}\frac{(-1)^j}{j^3 B_j}.
\]
We first derive the two evaluations proposed in \cite[Conjecture 1.1]{suneuler}:
\begin{equation}\label{UV}
 V\equiv-2\beta\pmod p,\qquad U\equiv\tfrac{56}{15}p\beta\pmod{p^2}.
\end{equation}
For $1\le j\le h$ one has $B_{p-j}\equiv-2p/(j B_j)\pmod{p^2}$. Indeed $(2p-2j)!/p\equiv-(p-2j)!$ and $(p-j)!\equiv(-1)^j/(j-1)!$ modulo $p$ by Wilson's theorem. Mao's congruence \cite[Theorem 1.1, arXiv v2]{maotail} gives
\[
 -\frac{p^2}4\sum_{j=1}^{h}\frac{16^j}{j^3B_j^2}
 \equiv\sum_{k=h+1}^{p-1}\frac{B_k^2}{k16^k}
 \equiv-\frac{21}2 H\pmod{p^3}.
\]
Hence the sum on the left without its prefactor is $-14\beta$ modulo $p$. To relate it to $V$ use the finite Ap\'ery identity
\[
 5\sum_{k=1}^m\frac{(-1)^{k-1}}{k^3 B_k}
 =2\sum_{k=1}^m k^{-3}+\sum_{k=1}^m Y_m(k),\qquad
 Y_m(k)=\frac{(-1)^{k-1}}{k^3\binom mk\binom{m+k}k}.
\]
For verification let $c_m(k)=2k(m+k)/m^2$. For $1\le k<m$ direct cancellation gives
\[
 Y_m(k)-Y_{m-1}(k)=c_m(k+1)Y_m(k+1)-c_m(k)Y_m(k).
\]
Since $c_m(m)=4$ and $c_m(1)Y_m(1)=2/m^3$, first differences prove the formula from $m=1$. At $m=h$ the binomial product is $(-1)^k B_k^2/16^k$ modulo $p$. Therefore $-5V\equiv2K_3+14\beta\equiv10\beta\pmod p$. Finally Tauraso's congruence \cite{taur}, also recorded in \cite[Remark 1.2]{suneuler}, gives
\[
 U+2pV\equiv\sum_{j=1}^{p-1}\frac{(-1)^jB_j}{j^2}\equiv\frac{4H}{5p}\pmod{p^2},
\]
using the same reversal. This proves \eqref{UV}.

By \eqref{reflect}, $S_{h+1}=\mathcal A_{h+1}(-p/2)$. At $1\le j<p$ expansion of the rising factorial gives
\[
 f_j(\pm p/2)\equiv\frac{p^4(-1)^j B_j}{16j^2}
 \left(10\pm p\left(\frac6j+20\sum_{i=1}^{j-1}\frac1i\right)\right)
 \pmod{p^6}.
\]
The linear terms cancel for $j\le h$ on adding the two truncations and vanish for $j>h$ by $p\mid B_j$. Reversing the tail again gives
\[
 \mathcal A_p(p/2)+S_{h+1}
 \equiv2p^2+\tfrac54p^4(U+pV)
 \equiv2p^2+\tfrac{13}6p^5\beta\pmod{p^6}.
\]
Subtracting the value at $p/2$ proves the half formula.
\end{proof}

\section{From the negative base to the positive base}\label{pos31}
\subsection{A change of direction and a free parameter}
The sums in Conjecture~31 admit a common system of first differences.
We take the shift suggested by Guillera's example \cite[Example 53]{guillera},
change direction to recover row 31a on the horizontal axis, and
introduce a parameter $v$ to keep the leading coefficient of the
division a unit even at five. All identities used here can be checked
directly. Write $S_n^a,S_n^b$ for the two sums. With $n\ge1,k\ge0$ put
\[
 T(n,k,v)=\frac{t_n(v)}{2n}
 \frac{(1-v)_k^3(2n)_k}{(1-v-n)_k(1+n)_k^3},
 \qquad t_n(v)=(-1)^n B_n\left(\frac{(v)_n}{n!}\right)^4 .
\]
We first use rational functions of $v$. In particular,
\[
 T(n,0,1/2)=\frac{(-1)^n B_n^5}{2n\cdot256^n},\qquad
 T(n,n,1/2)=\frac{B_n^4 C_n}{3n\cdot4096^n}.
\]
Use the variables $x,z,v$ in the following polynomials:
\begin{align*}
 A&=z-x+1-v,\qquad B=(z+1-v)^3(2x+z),\\
 E&=(x+v)^3(2x+z)(2x+z+1),\\
 a&=(x+v)^3(x+v-z),\qquad b=v(v-z)^3,\\
 f&=48(x+2z+1-v),\qquad w=48(x+2v-z),\\
 g&=48\{x(5x^2+6vx+2v^2)+z(3x^2+3vx+v^2)\}.
\end{align*}
Write $P^+,P^\to,P^*$ for incrementing $x,z,v$ respectively in $P$.
For $x=n,z=k$ we have
\[
 \frac{T^+}{T}=\frac{E(A-1)}{(x+1)^3(x+z+1)^3},\qquad
 \frac{T^\to}{T}=\frac{B}{A(x+z+1)^3},\qquad \frac{T^*}{T}=\frac ab .
\]
Define
\[
 G=Tg,\qquad F=x^3 T f/A,\qquad V=x^3(x+z)^3T w/b .
\]
Then $\Delta_n F+\Delta_k G=0$ and $\Delta_k V=\Delta_v F$
for the respective forward differences. Indeed the identities after
clearing denominators are
\begin{align}
 B g^\to-A(x+z+1)^3g
 &=x^3(x+z+1)^3 f-AE f^+,\label{closedpair}\\
 (2x+z)(v-z)^3 w^\to+A(x+z)^3 w
 &=A(x+v)^3 f^*+b f,\label{twoparam}
\end{align}
which follow by expansion. Now put
\[
 L(n,k,v)=12\mathcal A_n(v)-\sum_{j=0}^{k-1}F(n,j,v).
\]
At $k=0$, $G=12 f_n(v)$ and $V=12D_n(v)$ in the notation for
row 31a. Using \eqref{shift} and the two difference identities thus gives
\[
 \Delta_n L=G,\qquad -\Delta_k L=F,\qquad -\Delta_v L=V .
\]
At $v=1/2$ the diagonal difference is $G(n,n,1/2)-F(n+1,n,1/2)$.
Indeed at $z=x,v=1/2$ one finds
\[
 g-\frac{E f^+}{(2x+1)^3}=3x(74x^2+27x+3).
\]
As $L(1,1,1/2)=12-9=3$, this proves $L(n,n,1/2)=S_n^b$.

\subsection{A common quotient for the two rows}
Now set $\mathcal R=\Zp\langle x,z,v\rangle$. For each $p>3$ we claim there is
$Q\in\mathcal R$, constant modulo $p$, with
\begin{equation}\label{shared}
 L(pn,pk,pv)-p^2L(n,k,v)=-p^5 n^3(n+k)^3 T(n,k,v) Q(n,k,v).
\end{equation}
For fixed integers $n\ge1,k\ge0$ the equality holds off any poles
and extends after clearing denominators.

\begin{proof}
From the factors in $T$, the ratio $pT(pn,pk,pv)/T(n,k,v)$ is the
evaluation of
\[
 U=R(x,x)R(x,v)^4
 \frac{R(z,-v)^3 R(z,2x)}{R(z,-v-x)R(z,x)^3}\in1+p^3\mathcal R ,
\]
where $R$ is given in Lemma~\ref{norm}. For example, use
$(2n)_k=(2n)(1+2n)_k/(2n+k)$ for the factor involving $2x$.
Moreover $(U-1)/p^3$ reduces modulo $p$ to a polynomial of total
degree at most three. In the proof of that lemma, at order $p^3$
the coefficient in $G(i+c)/G(i)$ is a combination of
$(i+c)^j-i^j$ for $1\le j\le3$. Summing over $0\le i<a$ gives
total degree at most three in $a,c$. For $r\ge4$ we have $r-v_p(r!)\ge4$, so no higher terms affect this assertion.

Write $\mathcal D=(L(pn,pk,pv)-p^2L(n,k,v))/p^2$.
Summing $p$ successive $v$-shifts at the upper scale gives
\[
 -\Delta_v\mathcal D=\frac{x^3(x+z)^3 T}{b}\,H,\quad
 H=w(U-1)+p^3 U a\sum_{s=1}^{p-1} w(px,pz,pv+s)
 \frac{\prod_{i=1}^{s-1} a(px,pz,pv+i)}
      {\prod_{i=1}^{s} b(px,pz,pv+i)} .
\]
Here and below the formulas use $x=n,z=k$. For $s\ge1$ the first
ratio of the upper $T$-terms is $a/b$ and all subsequent denominator
factors are units. This shows $H\in p^3\mathcal R$, with $H/p^3$
of total degree at most four modulo $p$.
Divide
\[
 H=p^3(a Q^*-bQ)+Y,\qquad \deg_x Y\le3 .
\]
As in Lemma~\ref{compat}, division modulo successive powers of $p$
gives a unique restricted quotient $Q$ and remainder $Y$, since
$a$ is monic of degree four in $x$ and translation in $v$ is invertible.
The degree bound on $H/p^3$ implies that $Q$ is constant modulo $p$.

Define $\mathcal L=\mathcal D+p^3x^3(x+z)^3 TQ$. Its three differences are
\[
 -\Delta_v\mathcal L=\frac{x^3(x+z)^3 T}{b}Y,\qquad
 -\Delta_k\mathcal L=\frac{x^3 T}{A}Z,\qquad
 \Delta_n\mathcal L=T C .
\]
Here $Z,C$ are restricted series over $\mathbb Q_p$. To see this, the
block giving $Z$ before correction is
\[
 U\sum_{s=0}^{p-1}
 \frac{A f(px,pz+s,pv)(pz+1-pv)_s^3 (p(2x+z))_s}
      {(p(z-x-v)+1)_{s+1}(p(x+z)+1)_s^3}-f .
\]
The only nonunit denominator factor, at $s=p-1$, is $pA$.
It cancels against $A$ and the initial $p$ in $(p(2x+z))_s$.
The correction subtracts $p^3(BQ^\to-A(x+z)^3 Q)$.
In particular $Z(0,0,v)=0$, since $U(0,0,v)=1$ and all terms with
$s>0$ vanish there. The block giving $C$ before correction is
\[
 \frac{U}{p^3}\sum_{s=0}^{p-1} g(px+s,pz,pv)
 \prod_{i=0}^{s-1}
 \frac{E(px+i,pz,pv)(A(px+i,pz,pv)-1)}
      {(px+i+1)^3(p(x+z)+i+1)^3}-g .
\]
All denominators inside the sum are units. The correction adds
$p^3(E(A-1)Q^+-x^3(x+z)^3 Q)$.

Commuting differences now gives \eqref{twoparam} with $(Y,Z)$ in
place of $(w,f)$ and \eqref{closedpair} with $(Z,C)$ in place of $(f,g)$.
These identities extend from positive integers $x,z$ and admissible
$v$ by uniqueness of restricted series. The first gives $\deg_x Z\le3$:
its left side has degree at most seven and its right operator raises
degree by four with leading coefficient translation and sign change.
The second then gives $\deg_x C\le5$, since the right side has degree
at most nine and the left operator raises degree by four. Both
arguments apply modulo every power of $p$ after clearing any constant
denominators.

On the horizontal axis $z=0$ the $v$-division is precisely the one
already solved for row 31a. In detail, there $a=(x+v)^4$, $b=v^4$,
and $H$ equals $24p^3$ times the series called $H(x,v)$ in
Lemma~\ref{compat}. The latter has zero remainder, since the vanishing
of $C$ in that proof implies $R_0=0$ by \eqref{vert} and
$\mathcal F_0=0$. Thus $Q(x,0,v)$ equals $24$ times the quotient
from that lemma. As $x^6T(x,0,v)=x^5t_x(v)/2$ at positive integers,
the exact identity in the proof of Theorem~\ref{tb} gives
$\mathcal L(n,0,v)=0$. In particular $C(x,0,v)=0$.

Whenever $C(x,j,v)=0$ at a nonnegative integer $j$,
\eqref{closedpair} for the remainders gives, at $z=j$,
\[
 BC^\to=x^3(x+j+1)^3 Z-AE Z^+ .
\]
The left side has degree at most six. If $Z(x,j,v)$ were nonconstant
in $x$, the right side would have degree $6+\deg_x Z(x,j,v)$ with
leading multiplier five. Here we work in characteristic zero, including
at $p=5$. Thus $Z(x,j,v)$ is constant in $x$. At $j=0$ it vanishes
since $Z(0,0,v)=0$. At $j>0$ setting $x=-j/2$ annihilates $B,E$
but leaves $x^3(x+j+1)^3\ne0$, again giving zero. It follows that
$C(x,j+1,v)=0$. Induction and the vertical difference now give
$\mathcal L(n,k,v)=0$, proving \eqref{shared}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tbpos}]\phantomsection\label{pbpos}
Return from $p/2$ to $1/2$ in the upper parameter. For $k=0$ or $n$ put
\[
 U_0(n,k)=\frac{pT(pn,pk,1/2)}{T(n,k,1/2)}\in1+p\Zp .
\]
Indeed the two explicit formulas for $T$ give this by Lemma~\ref{norm}
applied to $B_n,C_n$ and by Fermat's theorem. For $v_i=1/2+i$,
$0\le i<h$, all factors $b(pn,pk,v_i)$ are units. Thus
\[
 \frac{V(pn,pk,v_i)}{p^5 n^3(n+k)^3 T(n,k,1/2)}
 =U_0(n,k)\frac{w(pn,pk,v_i)}{b(pn,pk,v_i)}
  \prod_{j=0}^{i-1}\frac{a(pn,pk,v_j)}{b(pn,pk,v_j)}
 \equiv\frac{96}{v_i^3}\pmod p .
\]
Together with \eqref{shared} this shows that
\[
 \frac{L(pn,pk,1/2)-p^2L(n,k,1/2)}{p^5 n^3(n+k)^3 T(n,k,1/2)}
\]
is integral with a common residue for every $n$ and both choices of $k$.
At $(n,k)=(1,0)$, Theorem~\ref{tb} gives this residue as
$(-16)\cdot12\cdot(-7\beta/6)=224\beta$. On the diagonal the
denominator is $(8/3)(pn)^5 B_n^4 C_n/4096^n$. This gives both claims.
\end{proof}

\subsection{The endpoint and the interior terms}\label{phalfpositive}
For the rest of this section assume $p>5$ unless stated otherwise.
Write $N=h+1$, $D=4^h$, $c=B_h/D$ and
$H_j=\sum_{i=1}^j i^{-1}$ locally.
Use $K_s=\sum_{i=1}^h i^{-s}$ and $L_s=\sum_{i=1}^{p-1} i^{-s}$
as before. Our change of direction gives exactly
\[
 S_N^b=12 S_N^a-\sum_{j=0}^h F(N,j,1/2).
\]
Writing $d=2j+1$ and $M=(-1)^h D c^5$, substitution gives
\begin{equation}\label{product31}
 F(N,j,1/2)=48p^4 M\frac{d+p/2}{d^3}
 \prod_{i=1}^j\frac{1+p/i}{1-p/(2i)}
 \prod_{i=0}^j(1+p/(2i+1))^{-3}.
\end{equation}
Here $B_N=4pB_h/(p+1)$ and the factor $(1+p)^{-3}$ is included at
$i=0$ in the last product. At $j=h$ the last factor is $1/8$.
Since $\prod_{i=0}^{h-1}(1+p/(2i+1))=D$ and
$\prod_{i=1}^h(1-p/(2i))=(-1)^h c$, we get
\[
 F(N,h,1/2)=9p^2\frac{c^4}{D^2}\prod_{i=1}^h(1+p/i).
\]
Using $\prod_{i=1}^h(1-p/i)=(-1)^h Dc$, the logarithm of the
unit multiplying $9p^2$ is the sum over $1\le i\le h$ of
$6\log(1-p/(2i))-2\log(1-p/i)+\log(1+p/i)$.
It is congruent to $-p^2K_2/4+3p^3K_3/4$ modulo $p^4$.
An extra digit in the two half harmonic sums will give the endpoint
to precision $p^7$. We reduce the interior terms and the negative-base
half sum to three quantities.
Write $H=H_{p-1}$ and define for $p>5$
\[
 W_*=\sum_{j=1}^h\frac{16^j}{j^3 B_j^2},\qquad
 J_*=\sum_{j=1}^h\frac{H_j}{j^3},\qquad
 I_*=\frac{1}{3p^5}\sum_{j=0}^{h-1} F(N,j,1/2).
\]
Here $I_*$ is integral. Indeed \eqref{product31} gives
$p I_*\equiv16M(L_2-K_2/4)\equiv0\bmod p$.
\begin{lemma}\label{lastdigit}
At each prime $p>5$, the half-length formula modulo $p^7$ in
\cite[Conjecture 31(iii)]{sun} is equivalent to
\[
 W_*+8pJ_*-I_*\equiv88H/p^2\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
We need the higher precision
\[
 K_3\equiv6H/p^2\pmod{p^2},\qquad K_2\equiv-7H/p\pmod{p^3}.
\]
Indeed $L_4,K_4\equiv0\pmod p$ by the power sum and pairing,
$L_3\equiv0\pmod{p^2}$ by reversal and
$2H\equiv-pL_2\pmod{p^4}$. Thus the two pairings for $L_2$ in
the proof of Theorem~\ref{tb} hold modulo $p^3$, giving both claims.
The logarithm for the endpoint above holds modulo $p^5$ as the
quartic term contains $K_4$. Consequently
\[
 F(N,h,1/2)\equiv9p^2+\tfrac{225}4p^3H\pmod{p^7}.
\]

First, $\mathcal A_p(-p/2)\equiv p^2+p^3 H/2\pmod{p^7}$.
In fact $E_p(pt)\equiv1+pHt(t+1)\pmod{p^5}$ by the same power sums.
For $1\le i<p$, expansion of the ratio $(p(t+1))_i/(1+pt)_i$
in $E_p(pt+i)$ gives
\[
 D_p(pt+i)\equiv -4p^5(t+1)^4\left\{\frac{2}{i^3}
 +p\left(\frac{1-6t}{i^4}+\frac{8H_{i-1}}{i^3}\right)\right\}
 \pmod{p^7}.
\]
The sum vanishes since $\sum_{i=1}^{p-1}H_{i-1}/i^3\equiv0\pmod p$
by the same Bernoulli polynomial argument with the cubic coefficient
and $\mathcal B_{p-4}=0$. Hence only $D_p(pt)$ remains in the
difference. Summing from zero gives
$\mathcal A_p(pt)\equiv4p^2t^2+8p^3Ht^4\pmod{p^7}$
for all $t\in\Zp$ by continuity. This proves the specialization.

We next evaluate the omitted tail. For $1\le k\le m\le h$ use
\[
 Y_m(k;t)=\frac{(-1)^{k-1}(1+t)_{k-1}^2(1-t)_{m-k}}
 {(k+t)(1+t)_{m+k}},\qquad Y(t)=\sum_{k=1}^hY_h(k;t).
\]
The denominators are units for $t\in p\Zp$. With
$c_m(u)=2u(m+u)/m^2$, direct cancellation gives for $k<m$
\begin{align*}
 Y_m(k;t)-Y_{m-1}(k;t)
 &=c_m(k+1+t)Y_m(k+1;t)-c_m(k+t)Y_m(k;t).
\end{align*}
Summing over $k$ and then $m$ therefore yields
\[
 \sum_{m=1}^h(1+c_m(m+t))Y_m(m;t)
 =Y(t)+2\sum_{m=1}^h\frac{(1-t)_{m-1}}{m^2(1+t)_m}.
\]
At $t=-2p$ the last sum including its factor two is
$2K_3+8pJ_*$ modulo $p^2$, since $K_4\equiv0\pmod p$.
The left summand at $m=j$ is congruent modulo $p^2$ to
\[
 \frac{5(-1)^{j-1}}{j^3B_j}
 \left(1+p(2H_{2j}-4H_j+18/(5j))\right).
\]
On the other hand, from the factorial ratio we have
\[
 B_{p-j}\equiv-\frac{2p}{jB_j}
 (1+2p(H_{2j-1}-H_{j-1}))\pmod{p^3}.
\]
Indeed the complete product $\binom{2p-1}{p-1}$ is one modulo $p^2$,
and the removed factors give the indicated harmonic sums.
Substitution in $f_{p-j}(-p/2)$, using $H_{p-j-1}\equiv H_j\pmod p$,
gives precisely $-p^5/4$ times the preceding left summand modulo $p^7$.
By \eqref{reflect} we obtain
\[
 S_N^a\equiv p^2+p^3 H/2+\tfrac14p^5(Y(-2p)+2K_3+8pJ_*)\pmod{p^7}.
\]

It remains to remove the shift in $Y$. We have
$Y(-2p)\equiv2Y(-p)-Y(0)\pmod{p^2}$ by first-order expansion, and
$Y(0)\equiv-W_*\pmod{p^2}$ by pairing the factors
$(1/2-p/2)_j(1/2+p/2)_j$. For each $j$, the logarithmic derivative
of $Y_h(j;t)$ at zero is
\[
 2H_j-3/j-H_{h-j}-H_{h+j}
 \equiv4H_j-4H_{2j}-2H_h-3/j\pmod p .
\]
Since $D^{-4}\equiv1+2pH_h\pmod{p^2}$ by the two products above,
the reversal formula for $B_{p-j}$ yields
\[
 Y_h(j;-p)\equiv\frac{4}{p^2}
 \frac{B_{p-j}^2}{(p-j)16^{p-j}}\pmod{p^2}.
\]
Thus $Y(-p)\equiv-42H/p^2\pmod{p^2}$ by the full precision of
\cite[Theorem 1.1, (1.3)]{maotail}. We have shown
\[
 S_N^a\equiv p^2-\tfrac{41}{2}p^3H+
 \tfrac14p^5(W_*+2K_3+8pJ_*)\pmod{p^7}.
\]
Substitution in the change of direction and the endpoint formula
proves the equivalence.
\end{proof}

\subsection{Odd harmonic moments and the inverse central square}
Write $Z=H/p^2$. In this subsection and the next let an unmarked sum
over $k$ run from $1$ to $h$. Locally, independently of the notation in row 74, put
\[
 U_k=\sum_{i=1}^k\frac1{2i-1},\qquad
 V_k=\sum_{i=1}^k\frac1{(2i-1)^2},\qquad
 H_k^{(2)}=\sum_{i=1}^k\frac1{i^2}.
\]
We record the harmonic inputs, with the equation numbering of the
second arXiv version of \cite{maotail}.
\begin{lemma}\label{odd31}
For $p>5$,
\begin{align*}
 \sum_k\frac{U_k}{k^2}&\equiv-\frac{21}4 Z+\frac p2 J_*,
 &\sum_k\frac{H_k}{k^2}&\equiv\frac32 Z-pJ_*\pmod{p^2},\\
 \sum_k\frac{U_k^2}{k^2}&\equiv\sum_k\frac{U_k}{k^3}\equiv\frac12J_*,
 &\sum_k\frac{V_k}{k^2}&\equiv-J_*\pmod p.
\end{align*}
\end{lemma}
\begin{proof}
In Mao's notation $X\equiv Z/2\bmod p^2$ by \cite[(viii)]{maotail}.
Combining (2.3) and (2.4) there gives the first assertion. In the
proof of Lemma~2.3 of that paper, $\sum_k H_{2k}/k^2\equiv-9X\bmod p^2$.
Since $H_{2k}=U_k+H_k/2$, the second assertion follows.
For the remaining sums use
\[
 A=\sum_{1\le i<j<p}\frac{(-1)^j}{ij^3}.
\]
Lemma~2.4 there gives $4A\equiv J_*\bmod p$ since $K_4\equiv0\bmod p$.
Equations (2.7) and (2.9) of \cite{maotail} give $2A$ and
$4A-J_*/2$ respectively for the first two sums of weight four.
Lemma~2.5 there gives zero for the sum of all three, finishing the proof.
\end{proof}

\begin{lemma}\label{W31}
For every prime $p>5$,
\[
 W_*\equiv 42Z+4pJ_*\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
For an indeterminate $a$ consider the rational functions
\[
 R_j(a)=\frac{(j-1)!^2}{(1+a)_j(-a)_j},\quad
 W(a)=\sum_{j=1}^h\frac{R_j(a)}j,\quad
 C(a)=\prod_{j=1}^h(1-a^2/j^2)^{-1}.
\]
Thus $W(-1/2)=W_*$. The ratio $R_j(a)/R_j(a-1)=(a-j)/(a+j)$
and the identity
\[
 (j+1-a)R_{j+1}(a-1)-(j-a)R_j(a-1)
 =\frac{a^2}{j+a}R_j(a-1)
\]
give
\begin{equation}\label{Wstep31}
 W(a)-W(a-1)=\frac{2}{a^3}(1-C(a)).
\end{equation}
Indeed, the two endpoint values of $(j-a)R_j(a-1)$ at $j=1,h+1$
are $1/a,C(a)/a$.

First set $a=-p/2$. Since
\[
 \frac{R_j(a)}j=-\frac1{aj^2(1+a/j)}
   \prod_{i=1}^{j-1}(1-a^2/i^2)^{-1},
\]
expansion in $a$ gives
\[
 W(-p/2)\equiv\frac{2K_2}p+K_3+\frac p2\sum_k\frac{H_k^{(2)}}{k^2}
 \equiv-8Z\pmod{p^2}.
\]
Here $\sum_k H_k^{(2)}/k^2=(K_2^2+K_4)/2\equiv0\bmod p$
and we used $K_2\equiv-7pZ\bmod p^3$ and $K_3\equiv6Z\bmod p^2$
as in Lemma~\ref{lastdigit}.

To sum \eqref{Wstep31}, observe that
\[
 \frac{C(a+1)}{a+1}=\frac{C(a)}a\frac{a-h}{a+h+1}.
\]
With $a_k=k-p/2$ this gives
\[
 \frac{C(a_k)}{a_k}=-\frac2p C(-p/2)
       \prod_{i=1}^k\left(1-\frac{2p}{2i-1}\right).
\]
All these are rational identities with nonzero denominators at the
indicated arguments. Although the displayed factor has a pole of order
one at $p$, we have $C(-p/2)\equiv1\bmod p^3$ since $p\mid K_2$.
Also $\sum_k a_k^{-3}\equiv K_3\bmod p^2$ since $K_4\equiv0\bmod p$.
Summing from $a_1$ to $a_h=-1/2$ gives
\[
 W_*\equiv4Z+\frac4p
 \sum_k\frac{1}{(k-p/2)^2}\prod_{i=1}^k\left(1-\frac{2p}{2i-1}\right)
 \pmod{p^2}.
\]
The sum following $4/p$ equals, modulo $p^3$,
\begin{align*}
 K_2+pK_3-2p\sum_k\frac{U_k}{k^2}
 +p^2\left(\frac34K_4-2\sum_k\frac{U_k}{k^3}
    +2\sum_k\frac{U_k^2-V_k}{k^2}\right)
 &\equiv\frac{19}2 pZ+p^2J_* .
\end{align*}
The last congruence is Lemma~\ref{odd31} together with the stated
values of $K_2,K_3,K_4$. Substituting proves the lemma.
\end{proof}

\subsection{The mixed harmonic sum and the interior product}
\begin{lemma}\label{mixed31}
For $p>5$ we have
\[
 \sum_k\frac{H_k^2-4U_kH_k}{k^2}\equiv 2J_*\pmod p.
\]
\end{lemma}
\begin{proof}
For a string $\mathbf s=(s_1,\ldots,s_r)$ of positive integers put
\[
 M_{\mathbf s}=\sum_{h\ge i_1>\cdots>i_r\ge1}
 \frac1{i_1^{s_1}\cdots i_r^{s_r}},\qquad
 \operatorname{Li}_{\mathbf s}(x)=\sum_{i_1>\cdots>i_r\ge1}
 \frac{x^{i_1}}{i_1^{s_1}\cdots i_r^{s_r}} .
\]
We write the indices without commas and take $H_0=0$.
In particular $M_j=K_j$ for one index. The linear map
$[x^h](1-x)^{-1}(\,\cdot\,)$ takes $\operatorname{Li}_{\mathbf s}$ to
$M_{\mathbf s}$. Apply it to
$\operatorname{Li}_1(\operatorname{Li}_{21}+\operatorname{Li}_3)$.
Its value by convolution is
$\sum_k H_k H_{h-k}/k^2$. By shuffling the two strings it is also
\[
 M_{121}+3M_{211}+M_{13}+M_{22}+2M_{31}.
\]
Indeed the word for an index $s$ is $0^{s-1}1$, with the symbols
$0,1$ acting on a series by integration from $0$ to $x$ against
$dt/t,dt/(1-t)$ respectively. These formulas follow termwise from
the defining series, starting with the constant function $1$ for the empty word. The product rule for differentiation then gives all
interleavings with multiplicity by induction on word length.
Here the inserted symbol $1$ meets the words $011$ and $001$.
Ordering the summation indices in the finite product,
including ties, gives
\[
 K_1(M_{21}+K_3)
 =M_{121}+2M_{211}+M_{31}+M_{22}+M_{13}+M_{31}+K_4 .
\]
Subtracting, since $\sum_k H_k/k^2=M_{21}+K_3$, yields
\[
 \sum_k\frac{H_k(H_{h-k}-K_1)}{k^2}=M_{211}-K_4 .
\]
But $H_{h-k}-K_1=-2\sum_{i=1}^k(p-(2i-1))^{-1}\equiv2U_k\bmod p$.
Also
\[
 \sum_k\frac{H_k^2}{k^2}=2M_{211}+M_{22}+2M_{31}+K_4,
 \qquad J_*=M_{31}+K_4.
\]
As $M_{22}=(K_2^2-K_4)/2\equiv K_4\equiv0\bmod p$, these identities
give the assertion.
\end{proof}

\begin{lemma}\label{I31}
For $p>5$ the interior contribution satisfies
\[
 I_*\equiv -46Z+12pJ_*\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
Put $E=F(N,h,1/2)/(9p^2)\equiv1\bmod p^3$ by Lemma~\ref{lastdigit}.
In the product for $F$ use $j=h-k$, so $d=p-2k$. We obtain exactly
\begin{align*}
 \frac{I_*}4&=\frac Ep\sum_k\frac{R_k}{k^2},\\
 R_k&=\frac{1-3p/(4k)}{(1-p/k)^3}
  \prod_{i=1}^k\frac{(1-p/i)^3}{(1-p/(2i))^3(1-3p/(2i-1))}.
\end{align*}
To verify the reversal, $E$ is $M$ times the two products in
\eqref{product31} with upper limits $h$ and $h-1$, respectively.
Removing the last $k$ factors of the first product at the indices
$h+1-i$ contributes $\prod_{i=1}^k(1-3p/(2i-1))^{-1}$.
Removing the last $k-1$ factors of the second at $h-i$ contributes
$\prod_{i=1}^{k-1}((1-p/i)/(1-p/(2i)))^3$. Extending this to $k$
combines with $4(d+p/2)/d^3$ to give the remaining prefactor.

The logarithm of $R_k$ modulo $p^3$ is $pA_k+p^2 B'_k$, where
\[
 A_k=3U_k-\frac32 H_k+\frac9{4k},\qquad
 B'_k=\frac92V_k-\frac98 H_k^{(2)}+\frac{39}{32k^2}.
\]
Exponentiating and using $E\equiv1\bmod p^3$ yields
\[
 \frac{I_*}4\equiv
 \frac{K_2}p+\sum_k\frac{A_k}{k^2}
   +p\sum_k\frac{B'_k+A_k^2/2}{k^2}\pmod{p^2}.
\]
By Lemmas~\ref{lastdigit} and~\ref{odd31} the first two terms total
\[
 -7Z+3(-21Z/4+pJ_*/2)-\tfrac32(3Z/2-pJ_*)+\tfrac94(6Z)
 =-\tfrac{23}2 Z+3pJ_*\pmod{p^2}.
\]
As $K_4$ and $\sum_k H_k^{(2)}/k^2$ both vanish modulo $p$,
the last sum, before multiplication by $p$, reduces modulo $p$ to
\begin{align*}
 &\frac92\sum_k\frac{V_k+U_k^2}{k^2}
 +\frac98\sum_k\frac{H_k^2-4U_k H_k}{k^2}
 +\frac{27}4\sum_k\frac{U_k}{k^3}-\frac{27}8 J_*\\
 &\qquad\equiv\frac92(-J_*+J_*/2)+\frac98(2J_*)
            +\frac{27}4(J_*/2)-\frac{27}8 J_*=0
\end{align*}
by Lemmas~\ref{odd31} and~\ref{mixed31}. This proves the claim.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{halfpositive}]\phantomsection\label{finish31}
For $p>5$ Lemmas~\ref{W31} and~\ref{I31} give
\[
 W_*+8pJ_*-I_*\equiv(42+46)Z+(4+8-12)pJ_*=88Z\pmod{p^2}.
\]
Lemma~\ref{lastdigit} now proves the asserted congruence.
At $p=3$ the half sum is $135/32$, whose difference from
$27-(9/4)\cdot27\cdot(3/2)$ is $3^7/32$.
For completeness the full sum is $4852575/1048576\equiv270\bmod 3^6$,
in agreement with $3p^2+7p^5\mathcal B_0$.
\end{proof}

\section{Code and reproducibility}
The reference archive for the six manuscripts contains the programs and records for this work; see the reproducibility supplement at Zenodo~\cite{zenodo2026}.

All four programs use Python 3 with assertions enabled. The recorded checks compare exact rational or modular evaluations with the formulas in the text.
\paragraph{The two shifts.}
Run \texttt{python jets31.py} with assertions enabled. Using exact fractions, this checks the two-scale product, the formula for $H$ in Lemma~\ref{compat}, and integrality of the deformed quotient for $p=5,7,11,13$, $1\le n\le4$ and $z=1/2,-1/3,1/4,2$. It computes the four Taylor coefficients on both sides of \eqref{jets} at $N=2$ for each such prime and both choices of $a$. It also checks the determinant, the exceptional basis recurrence, the uniform valuation bound for $0\le N\le7$ and six normalized dilations, including $n=624,625$ at five. Output is in \texttt{jets31.txt}. Theorem~\ref{tb} is proved without these computations.

Run \texttt{python diagonal31.py} to check the positive-base argument with exact rational arithmetic. It verifies the three shifts at $v=1/2,-1/3$, both paths to $L$, the dilated product, the vertical discrepancy and the common first digit for $p=5,7,11,13,17,19$ on a rectangle with $0\le k\le5$, $1\le n\le5$, including negative lower indices of the half factorial. The script also checks the normalized digit on selected longer diagonals with carries. Output is in \texttt{diagonal31.txt}. The script checks the separated endpoint and interior of the half-length shift, the reduction of $S_N^a$ modulo $p^7$ and both congruences in Lemmas~\ref{W31} and~\ref{I31} at every prime $7\le p\le199$. Theorem~\ref{tbpos} and Corollary~\ref{halfpositive} do not rely on these checks.

\paragraph{The two tests for the last digit.}
The additional program \texttt{last31.py} independently evaluates the half sum at base $4096$ and the identities in Lemmas~\ref{W31} and~\ref{I31}. For the sum use successive terms of $B_k^4 C_k/4096^k$ with ratio
\[
 \frac{1}{4096}\left(\frac{2(2k-1)}k\right)^3
 \frac{3(3k-1)(3k-2)}{k^2}.
\]
This uses only unit denominators through $h$. For the second computation form $W_*$ modulo $p^2$ by successive multiplication of $16^j/B_j^2$ by $4(j+1)^2/(2j+1)^2$ and accumulate $J_*$ modulo $p$. Use the products in \eqref{product31} for the interior sum. After taking out $3p^4$, the remaining sum is computed modulo $p^3$ and divided by $p$ only after checking integrality. Invert the nonzero residues modulo $p^7$ by a backward factorial pass. Run
\begin{verbatim}
python3 last31.py > last31.csv
\end{verbatim}
The columns contain the prime, the direct half sum modulo $p^7$, $H/p^2$ modulo $p^2$, and $W_*,J_*,I_*$ to the precisions above. All $1226$ primes $7\le p\le10000$ pass the direct test modulo $p^7$, the two identities and their combination. The proof for arbitrary primes is independent of this calculation.

Run \texttt{python3 checkW.py} with assertions enabled. For each of the $12$ primes from $7$ to $47$ this program checks \eqref{Wstep31}, the product for $C(a_k)/a_k$ and the reversed expression for each term of $I_*$ by exact fraction arithmetic. It then checks the harmonic reductions of Lemmas~\ref{odd31} and~\ref{mixed31} and the evaluation of $W_*$ at all $666$ primes from $7$ to $4999$. In particular, the three-index sum $M_{211}$ is computed by accumulating $M_{11}$ before adjoining each new index. All inverses are taken at units. The recorded output is \texttt{checkW.txt}.

\subsection*{Provenance statement}
ChatGPT and OpenAI Codex assisted with mathematical exploration, the development
of the arguments, drafting, restructuring and computational checks. This
manuscript is intended for author and independent review. No formal
verification or independent human validation is claimed.

\end{document}